\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{graphicx}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{enumitem}
\usepackage[labelfont=bf,labelsep=period,font=small]{caption}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{microtype}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Volumes of the ideal Platonic solids as Dirichlet L-values},
  pdfauthor={Guilherme Ferreira da Silva}
}

\graphicspath{{figs/}{./}}

\makeatletter
\renewcommand*{\@seccntformat}[1]{\csname the#1\endcsname\csname sec@punct@#1\endcsname\quad}
\newcommand*{\sec@punct@section}{.}
\makeatother

\newcommand{\runin}[1]{\par\addvspace{\smallskipamount}\noindent\textbf{\boldmath#1}\space\ignorespaces}

\newcommand{\estado}[1]{{\scshape #1}}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\VT}{V_{\mathrm{T}}}
\newcommand{\VO}{V_{\mathrm{O}}}
\newcommand{\VC}{V_{\mathrm{C}}}
\newcommand{\VD}{V_{\mathrm{D}}}
\newcommand{\VI}{V_{\mathrm{I}}}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\reg}{reg}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\artanh}{artanh}

\DeclareFontEncoding{OT2}{}{}
\DeclareFontSubstitution{OT2}{wncyr}{m}{n}
\DeclareFontFamily{OT2}{wncyr}{\hyphenchar\font=-1 }
\DeclareFontShape{OT2}{wncyr}{m}{n}{<-> wncyr10}{}
\DeclareSymbolFont{cyrletters}{OT2}{wncyr}{m}{n}
\DeclareMathSymbol{\Lob}{\mathord}{cyrletters}{"4C}

\theoremstyle{plain}
\newcommand{\statementname}{}
\newtheorem*{statementbase}{\statementname}
\newenvironment{statement}[1]{\renewcommand{\statementname}{#1}\begin{statementbase}}{\end{statementbase}}

\title{Volumes of the ideal Platonic solids as Dirichlet $L$-values}
\author{Guilherme Ferreira da Silva}
\date{\small plano de inflexão (independent) \(\cdot\) December 2026 \(\cdot\) version 1 \(\cdot\) preprint, not peer reviewed \(\cdot\) \url{https://doi.org/10.5281/zenodo.25237964}\endgraf}

\begin{document}

\maketitle

\begin{abstract}
We write the volumes of the five regular ideal polyhedra in hyperbolic 3-space as linear combinations, with explicit algebraic coefficients, of the values $L(2,\psi)$ of five odd primitive Dirichlet characters $\psi$. For the tetrahedron, the cube and the octahedron this is classical or nearly so: their volumes are $G$, $5G$ and $4K$, where $G = (3\sqrt{3}/4)\, L(2,\chi_{-3})$ is Gieseking's constant and $K = L(2,\chi_{-4})$ is Catalan's constant. Starting from a formula of Drewitz and Kellerhals, we show that the dodecahedron has volume $11G + (15\sqrt{15}/8)\, L(2,\chi_{-15})$; and we prove that the icosahedron has volume $-(5/4)\Real[(1 - 5i)\,\bar\tau\, L(2,\chi)]$, where $\chi$ is the quartic character modulo~5 with $\chi(2) = i$ and $\tau$ is its Gauss sum. Such formulas are what the work of Borel and Zagier leads one to expect; we did not find them written, and the proofs are short. We add two elementary facts that arose alongside: a regular ideal tetrahedron and its rotation by $\pi/3$ about its symmetry axis through a vertex meet in a pyramid of volume $G/2$; and two regular ideal $n$-gons, one rotated by $\pi/n$, meet in a regular $2n$-gon with sides of length $\log(1 + 2\cos(\pi/n))$, where $1 + 2\cos(\pi/n)$ is an algebraic unit exactly when $n$ is not of the form $3\cdot 2^k$. Finally, we show that if these five $L$-values are algebraically independent over $\Qbar$, as asserted by a theorem of OpenAI's Lean library (\path{DirichletOverOne.assembled}) that has a compiling formal proof but no published human-readable proof, then the volumes of the ideal tetrahedron, octahedron, dodecahedron and icosahedron are algebraically independent over $\Qbar$. An identity for the dodecahedron at the second complex place of $\QQ(\sqrt{-3}, \sqrt{5})$, which bears on its scissors-congruence class, is only numerical and is kept apart in a remark; for the icosahedron the corresponding computation is exact. Every identity is checked numerically by a script deposited with the note, to 80 digits except for a few independent cross-checks done at lower precision (\S9).
\end{abstract}

\section{Introduction}

Each Platonic solid has a regular ideal realization in hyperbolic space $\HH^3$, unique up to isometry: in the projective (Klein) model it is the Euclidean regular solid inscribed in the sphere at infinity. Its dihedral angles are $\pi/3$ for the tetrahedron, the cube and the dodecahedron, $\pi/2$ for the octahedron and $3\pi/5$ for the icosahedron: the link of an ideal vertex at which $q$ faces meet is a Euclidean regular $q$-gon, so the dihedral angle is $\pi - 2\pi/q$. We write $\VT$, $\VO$, $\VC$, $\VD$ and $\VI$ for the volumes of the regular ideal tetrahedron, octahedron, cube, dodecahedron and icosahedron.

Each of these volumes is a finite sum of values of Lobachevsky's function $\Lob$ (\S2) at rational multiples of $\pi$, by Milnor's method \cite{Mil} and Fact~O below, and the work of Borel \cite{Bor} and Zagier \cite{Zag} leads one to expect expressions in values at $s = 2$ of Dirichlet $L$-functions of odd characters, with simple algebraic coefficients. For the tetrahedron and the octahedron these expressions are classical: $\VT = G = (3\sqrt{3}/4)\, L(2,\chi_{-3})$, Gieseking's constant, and $\VO = 4K = 4L(2,\chi_{-4})$, with $K$ Catalan's constant. This note writes out the other three, with complete proofs: $\VC = 5G$, $\VD = 11G + (15\sqrt{15}/8)\, L(2,\chi_{-15})$ and $\VI = -(5/4)\Real[(1 - 5i)\,\bar\tau\, L(2,\chi)]$, with $\chi$ the quartic character modulo~5 with $\chi(2) = i$ and $\tau$ its Gauss sum.

The proofs are short computations with Milnor's formula for ideal tetrahedra, a classical formula for orthoschemes and a Gauss-sum identity; we claim no new method. The explicit forms are of interest mainly for what they show. The icosahedron, with which we begin, is the only one of the five whose expression involves a character that is not quadratic. That no $\Qbar$-linear combination of values $L(2,\psi)$ with $\psi$ quadratic equals $\VI$ is not known unconditionally: it follows from Theorem~A below, and Remark~7.4 proves the analogous statement for classes in the pre-Bloch group. The dodecahedron mixes two imaginary quadratic fields, $\QQ(\sqrt{-3})$ and $\QQ(\sqrt{-15})$, whose characters are the odd characters of the field $\QQ(\sqrt{-3}, \sqrt{5})$ attached to it (Remark~7.2).

Two elementary facts arose alongside, from questions about rotated polygons and polyhedra (Propositions 4 and~5, in \S5). Finally, OpenAI's Lean library \cite{OAI} contains a formally proved theorem asserting the algebraic independence of Dirichlet $L$-values (Theorem~A in \S2). With the explicit forms, it gives the algebraic independence of $\VT$, $\VO$, $\VD$ and $\VI$ (Theorem~3). Theorem~A has no published human-readable proof, so we state Theorem~3 as an implication and regard its conclusion as conditional. Section~7 gathers remarks on Bianchi orbifolds and on the second complex place of the fields involved (a complex place is a pair of complex-conjugate embeddings into $\CC$); for the dodecahedron, one identity there is only numerical. Section~8 says what we found in the literature, and \S9 describes the numerical verification.

\section{Notation and statements}

\runin{Notation.} We write $\log$ for the natural logarithm and $\varphi = (1 + \sqrt{5})/2$. Clausen's function is $\Cl_2(\theta) = \sum_{k\geq 1} \sin(k\theta)/k^2$, and Lobachevsky's function, in Milnor's normalization \cite[\S7.1]{Mil}, is
\[
\Lob(x) = -\int_0^x \log\lvert 2\sin t\rvert\,\mathrm{d}t = \tfrac12 \sum_{k\geq 1} \sin(2kx)/k^2 = \tfrac12 \Cl_2(2x);
\]
\begin{sloppypar}\noindent
it is odd and has period $\pi$. We write $G = \Cl_2(\pi/3) = 2\Lob(\pi/6) = 3\Lob(\pi/3) = 1.01494\,16064\,09653\,62502\ldots$ (the last equality follows from Fact~D; see the end of \S3), Gieseking's constant, and $K = \Cl_2(\pi/2) = 2\Lob(\pi/4) = 0.91596\,55941\,77219\,01505\ldots$, Catalan's constant. (Many authors write $G$ for Catalan's constant; here $G$ is Gieseking's constant and Catalan's constant is $K$.) For a Dirichlet character $\psi$ modulo~$N$, $L(s,\psi) = \sum_{m\geq 1} \psi(m)\, m^{-s}$ and $\tau(\psi) = \sum_{a \bmod N} \psi(a)\, e^{2\pi ia/N}$. For $D \in \{-3, -4, -15\}$, $\chi_D$ is the Kronecker symbol $(D/\cdot)$, the odd primitive character of conductor $\lvert D\rvert$. Finally, $\chi$ is the character modulo~5 with $\chi(2) = i$, so that $\chi(1), \chi(2), \chi(3), \chi(4) = 1, i, -i, -1$; $\bar\chi$ is its complex conjugate, $\chi_5 = (\cdot/5) = \chi^2$ is the even character of conductor~5, and
\[
\tau \coloneqq \tau(\chi) = -2\sin(4\pi/5) + 2i\sin(2\pi/5), \qquad \lvert\tau\rvert^2 = 5.
\]
\end{sloppypar}

\begin{statement}{Theorem 1}[the icosahedron]
The regular ideal icosahedron has volume
\begin{align*}
\VI &= 25\Lob(\pi/5) + 5\Lob(2\pi/5) = (5/2)[5\Cl_2(2\pi/5) + \Cl_2(4\pi/5)]\\
&= -(5/4)\Real[(1 - 5i)\,\bar\tau\, L(2,\chi)]\\
&= 13.52962\,81984\,83504\,53178\,69052\,96849\,24063\ldots
\end{align*}
Equivalently, $\VI = -(5/8)\,[(1 - 5i)\,\bar\tau\, L(2,\chi) + (1 + 5i)\,\tau\, L(2,\bar\chi)]$.
\end{statement}

\begin{statement}{Theorem 2}[the dodecahedron]
The regular ideal dodecahedron has volume
\begin{align*}
\VD &= 20G + 30[\Lob(11\pi/30) - \Lob(\pi/30)] = 11G + (15\sqrt{15}/8)\, L(2,\chi_{-15})\\
&= (33\sqrt{3}/4)\, L(2,\chi_{-3}) + (15\sqrt{15}/8)\, L(2,\chi_{-15})\\
&= 20.58019\,93538\,99993\,62800\,33595\,77604\,19872\ldots
\end{align*}
The first equality is formula \textup{(2--7)} of \cite{DK}, multiplied by \textup{120}; we rederive it from Fact~O in \S4.2.
\end{statement}

\begin{statement}{Theorem 3}[conditional]
Let $F$ be a field with $\Qbar \subseteq F \subseteq \CC$, and assume
\begin{center}
$(\mathrm{H}_F)$\quad $L(2,\chi_{-3})$, $L(2,\chi_{-4})$, $L(2,\chi_{-15})$, $L(2,\chi)$, $L(2,\bar\chi)$ are algebraically independent over $F$.
\end{center}
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\VT$, $\VO$, $\VD$ and $\VI$ are algebraically independent over $F$, and in particular over $\Qbar$;
\item if $\pi$ is algebraic over $F$, then $\pi$, $\VT$, $\VO$, $\VD$, $\VI$ are algebraically independent over $\Qbar$.
\end{enumerate}
Unconditionally, $\VC = 5\VT$. The hypothesis $(\mathrm{H}_F)$ is open; see the end of \S6. Theorem~A below would give it both for $F = F_1$ and for a field $F$ over which $\pi$ is algebraic.
\end{statement}

Under $(\mathrm{H}_{\Qbar})$, a polynomial $P \in \Qbar[X_{\mathrm{T}}, X_{\mathrm{O}}, X_{\mathrm{C}}, X_{\mathrm{D}}, X_{\mathrm{I}}]$ vanishes at $(\VT, \VO, \VC, \VD, \VI)$ if and only if it lies in the ideal generated by $X_{\mathrm{C}} - 5X_{\mathrm{T}}$; in particular $\VO/\VT$, $\VD/\VT$, $\VI/\VT$, $\VD/\VO$, $\VI/\VO$ and $\VI/\VD$ are transcendental.

\begin{statement}{Theorem A}[{\cite{OAI}}, formalized in Lean~4; see {\cite[\S1--2]{FdS}}]
Let $F_1$ be the subfield of $\CC$ generated over $\Qbar$ by the periods of 1-motives over $\Qbar$, and let $I$ be the set of pairs $(n, \psi)$ with $n \geq 2$ and $\psi$ a primitive Dirichlet character with $\psi(-1) = (-1)^{n-1}$. Then \textup{(i)} the family $(L(n, \psi))_{(n, \psi) \in I}$ is algebraically independent over $F_1$, and \textup{(ii)} its subfamily with $\psi$ non-trivial is algebraically independent over the compositum of $F_1$ and the field generated over $\Qbar$ by the multiple zeta values.
\end{statement}

In \cite{OAI}, $F_1$ is \path{IsOneMotivic.periodField}, and (i) and (ii) are the components \path{all} and \path{nontriv} of \texttt{DirichletOverOne := DirichletOver F1}, whose proof is the theorem \path{DirichletOverOne.assembled} at commit 0a7d702 \cite[\S1--2]{FdS}. We use only that $\Qbar \subseteq F_1$. \cite{OAI} also states that $F_1$ contains $\pi$ (the lemma \path{logField_le_F1}, under a class hypothesis that \cite{OAI} establishes separately, outside the chain rebuilt in \cite{FdS}); we do not use it, and obtain $\pi$ from (ii) instead. According to \cite{OAI}, the library was produced by an internal OpenAI model. Its formal proof compiles and is checked by Lean's kernel \cite[\S4]{FdS}, but we know of no published human-readable proof, and, to our knowledge, no mathematician outside OpenAI has reviewed it. The five characters of Theorem~3 are primitive, odd and non-trivial (Lemma~6.1), so the pairs $(2, \chi_{-3})$, $(2, \chi_{-4})$, $(2, \chi_{-15})$, $(2, \chi)$, $(2, \bar\chi)$ are five distinct elements of $I$. Hence (i) gives $(\mathrm{H}_F)$ for $F = F_1$, and (ii) gives it for the compositum in (ii), which contains $\pi^2 = 6\zeta(2)$, so that $\pi$ is algebraic over it. Theorem~A therefore implies both conclusions of Theorem~3. This deduction is not formalized.

Propositions 4 and~5, two elementary facts that do not involve $L$-values, are stated and proved in \S5.

\runin{Status of the statements.}

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{0.3\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{statement} & \textbf{status}\\
\midrule
Facts M, O, D (\S3) & \estado{cited} (\cite{Mil}, \cite{Kel}, \cite{DK}); used, not reproved\\
\midrule
Lemma P (\S3) & \estado{proved}\\
\midrule
Theorem 1 & \estado{proved} (\S4.1)\\
\midrule
Theorem 2 & \estado{proved} (\S4.2); the first equality is formula (2--7) of \cite{DK} times 120, rederived from Fact~O\\
\midrule
$\VT = G$, $\VO = 4K$, $\VC = 5G$ & the first two are \estado{classical} \cite[\S7.2]{Mil}; $\VC = 5G$ is \estado{proved} (\S4.3)\\
\midrule
Propositions 4 and 5 & \estado{proved} (\S5)\\
\midrule
Remark 5.3 & \estado{proved} trigonometric identities, with a reading\\
\midrule
Theorem 3 & the implication is \estado{proved} (\S6); the conclusion is \estado{conditional} on Theorem~A\\
\midrule
Remark 7.1 & \estado{proved} equalities of numbers (Humbert's formula and Theorems 1 and~2)\\
\midrule
Remark 7.2 & \estado{cited} results (\cite{NR}, \cite{MR}, \cite{NY}, \cite{Bor}, \cite{Sus}, \cite{Cox}); not used in any proof\\
\midrule
Remark 7.3 & the shapes are \estado{exact}; the identity at the second place is \estado{numerical} (80 digits); its consequences are \estado{conditional} and rely on cited results that we have not checked\\
\midrule
Remark 7.4 & the value is \estado{proved}; that the class is not a rational combination of Bianchi classes in the pre-Bloch group is \estado{proved}, using \cite{NY} on the Bianchi side; the scissors-congruence reading relies on cited results that we have not checked\\
\bottomrule
\end{tabularx}
\end{center}

\section{Tools}

\runin{Fact M} (Milnor \cite[\S7.2]{Mil}). In the upper half-space model, the ideal tetrahedron with vertices $\infty, z_1, z_2, z_3 \in \CC$ has volume $\Lob(\alpha) + \Lob(\beta) + \Lob(\gamma)$, where $\alpha, \beta, \gamma$ are the angles of the Euclidean triangle $z_1z_2z_3$. More generally, since the volume element is $\mathrm{d}x\,\mathrm{d}y\,\mathrm{d}t/t^3$, the region above a hemisphere of centre $c$ and radius $r$, over a planar region $\Omega$ inside its boundary circle, has volume $\iint_\Omega \mathrm{d}A/(2(r^2 - \lvert x - c\rvert^2))$.

\runin{Fact O} (orthoschemes with one ideal vertex). A tetrahedron $P_0P_1P_2P_3$ in $\HH^3$ is an orthoscheme if the line $P_0P_1$ is orthogonal to the plane $P_1P_2P_3$ and the line $P_2P_3$ is orthogonal to the plane $P_0P_1P_2$. Its dihedral angles at $P_0P_2$, $P_1P_2$ and $P_1P_3$ are right, and the other three, $a_1$ at $P_2P_3$, $a_2$ at $P_0P_3$ and $a_3$ at $P_0P_1$, are its essential angles. If $a_2 + a_3 = \pi/2$, the vertex $P_0$ is ideal and the volume is
\[
\tfrac14 [\Lob(a_1 + a_3) - \Lob(a_1 - a_3) + 2\Lob(\pi/2 - a_3)].
\]
This is Lobachevsky's formula \cite[Lemma~7.2.2]{Mil}, in the form of Kellerhals \cite{Kel}; with $a_1 = \alpha$ and $a_2 = \beta$ it is formula (2--3) of \cite{DK} (numbering of arXiv v1) for the orthoscheme $R(\alpha, \beta)$, after the reduction $\Lob(x + \pi) = \Lob(x)$. A regular ideal polyhedron $\{p, q\}$ has dihedral angle $\theta = \pi - 2\pi/q$ (\S1). Each face is cut into $2p$ right triangles (centre of the face, midpoint of an edge, vertex), and the cones over them from the centre of the polyhedron are $2p\cdot{}$(number of faces) copies of its characteristic orthoscheme, with $(P_0, P_1, P_2, P_3) = {}$(vertex, midpoint of an edge at it, centre of a face containing that edge, centre of the polyhedron) (Figure~1; for the counts see also \cite[pp.~7 and~44]{DK}). Its essential angles are $(a_1, a_2, a_3) = (\pi/p, \pi/q, \theta/2)$, and the condition $a_2 + a_3 = \pi/q + \theta/2 = \pi/2$ holds automatically: $P_0$ is the ideal vertex of the polyhedron.

We write $\{p, q\}$ for the regular polyhedron with $p$-gonal faces, $q$ at each vertex, and $[p, q, r]$ for the orthoscheme with essential angles $(\pi/p, \pi/q, \pi/r)$. The same symbol denotes the Coxeter group generated by the reflections in its faces, $[p, q, r]^+$ is its orientation-preserving subgroup, and $\HH^3/[p, q, r]$ is the orthoscheme viewed as an orbifold. Thus the characteristic orthoscheme of the tetrahedron $\{3, 3\}$ is $[3, 3, 6]$, that of the octahedron $\{3, 4\}$ is $[3, 4, 4]$, that of the cube $\{4, 3\}$ is $[4, 3, 6]$ and that of the dodecahedron $\{5, 3\}$ is $[5, 3, 6]$; that of the icosahedron $\{3, 5\}$, with essential angles $(\pi/3, \pi/5, 3\pi/10)$, is not of this form.

\begin{figure}[htbp]
\centering
\includegraphics{figura1.pdf}
\caption{(a) The characteristic orthoscheme $P_0P_1P_2P_3$ of a regular ideal polyhedron, drawn for the dodecahedron $\{5, 3\}$ in the Klein model, where $(a_1, a_2, a_3) = (\pi/5, \pi/3, \pi/6)$: $P_0$ is an ideal vertex, $P_1$ the midpoint of an edge at it, $P_2$ the centre of a face containing that edge and $P_3$ the centre of the polyhedron. Each edge of the orthoscheme carries its dihedral angle. (b) The same orthoscheme with $P_0$ sent to $\infty$ in the upper half-space, seen from above: the region over the right triangle $p_1p_2p_3$ (the projections of $P_1$, $P_2$, $P_3$) and above the hemisphere of radius $r$ centred at $p_1$ (dashed). The angles of the triangle are the dihedral angles at the vertical edges, and $\cos a_1 = \lvert p_1p_2\rvert/r$. With $(a_1, a_2, a_3) = (\pi/3, \pi/3, \pi/6)$ this is one of the twelve sectors of the second proof of Proposition~4. Both panels are drawn to scale from computed coordinates.}
\end{figure}

\runin{Fact D} (distribution; Milnor \cite[Lemma~7.1.4]{Mil}). For every integer $m \geq 1$, $\Lob(mx) = m\sum_{j=0}^{m-1} \Lob(x + j\pi/m)$. We use duplication, $\Lob(2x) = 2\Lob(x) + 2\Lob(x + \pi/2)$, and triplication, $\Lob(3x) = 3[\Lob(x) + \Lob(x + \pi/3) + \Lob(x + 2\pi/3)]$.

\begin{statement}{Lemma P}
Let $\psi$ be a primitive odd Dirichlet character modulo $N$. Then
\[
\sum_{j \bmod N} \bar\psi(j)\Cl_2(2\pi j/N) = -i\,\tau(\bar\psi)\, L(2, \psi).
\]
\end{statement}
\emph{Proof.} Since $\psi$ is primitive, $\sum_{j \bmod N} \bar\psi(j)\, e^{2\pi ijk/N} = \psi(k)\,\tau(\bar\psi)$ for every integer $k$, including those not prime to $N$ \cite[Thm.~9.7]{MV}; see also \cite[Ch.~9]{Dav}. Replacing $k$ by $-k$ and using $\psi(-1) = -1$, $\sum_j \bar\psi(j)\sin(2\pi jk/N) = -i\,\psi(k)\,\tau(\bar\psi)$. Multiply by $k^{-2}$ and sum over $k \geq 1$. \qed

For $N = 3$ we have $\tau(\chi_{-3}) = i\sqrt{3}$, and the lemma gives $2\Cl_2(2\pi/3) = \sqrt{3}\, L(2, \chi_{-3})$. Duplication at $x = \pi/3$ gives $\Lob(\pi/6) = (3/2)\Lob(\pi/3)$, so $G = 2\Lob(\pi/6) = 3\Lob(\pi/3)$ and $\Cl_2(2\pi/3) = 2\Lob(\pi/3) = (2/3)G$, and we recover the classical identity $G = (3\sqrt{3}/4)\, L(2, \chi_{-3})$. An identity of this kind, for imprimitive characters as well, is formula (A.1) in Appendix~A of \cite{Pak}.

\section{Proofs of the volume formulas}

\subsection{The icosahedron}

\runin{The geometric form.} In the Klein model, take the regular ideal icosahedron with a vertex $N$ at the north pole of the unit sphere. Its five neighbours $A_0, \ldots, A_4$ lie on the circle $z = 1/\sqrt{5}$, the next five vertices $B_0, \ldots, B_4$ on the circle $z = -1/\sqrt{5}$, rotated by $\pi/5$, and the last vertex $S$ at the south pole. Pass to the upper half-space by an isometry sending $N$ to $\infty$; on the sphere at infinity it is, up to a similarity, the stereographic projection $(x, y, z) \mapsto (x + iy)/(1 - z)$. Both circles have horizontal radius $2/\sqrt{5}$, and $(2/\sqrt{5})/(1 \mp 1/\sqrt{5}) = \varphi^{\pm 1}$; hence (Figure~2)
\[
A_k \mapsto \varphi\, e^{2\pi ik/5}, \qquad B_k \mapsto \varphi^{-1} e^{i\pi(2k+1)/5}, \qquad S \mapsto 0.
\]
The five faces at $N$ become vertical planes over the sides of the pentagon $A_0\cdots A_4$, and the other fifteen faces become hemispheres. The icosahedron is the union, with disjoint interiors, of the fifteen ideal tetrahedra spanned by $\infty$ and these faces (the cone from $N$ over the faces not containing $N$), and by Fact~M its volume is the sum of $\Lob(\alpha) + \Lob(\beta) + \Lob(\gamma)$ over the fifteen projected triangles. With indices modulo~5, they are of three kinds, five of each:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{triangle} & \textbf{angles} & {\boldmath$\Lob(\alpha) + \Lob(\beta) + \Lob(\gamma)$}\\
\midrule
$(0, B_k, B_{k+1})$ & $2\pi/5$ at $0$; $3\pi/10$, $3\pi/10$ & $\Lob(2\pi/5) + 2\Lob(3\pi/10)$\\
\midrule
$(A_k, A_{k+1}, B_k)$ & $\pi/5$, $\pi/5$; $3\pi/5$ at $B_k$ & $2\Lob(\pi/5) - \Lob(2\pi/5)$\\
\midrule
$(B_k, B_{k+1}, A_{k+1})$ & $2\pi/5$, $2\pi/5$; $\pi/5$ at $A_{k+1}$ & $\Lob(\pi/5) + 2\Lob(2\pi/5)$\\
\bottomrule
\end{tabular}
\end{center}
(using $\Lob(3\pi/5) = -\Lob(2\pi/5)$). The first triangle is isosceles with apex angle $2\pi/5$. In the second, $B_k$ lies on the perpendicular bisector of $A_kA_{k+1}$, at distance $\varphi^{-1}$ from $0$, while the midpoint of $A_kA_{k+1}$ is at distance $\varphi\cos(\pi/5) = \varphi^2/2$ (as $\cos(\pi/5) = \varphi/2$). The height is $\varphi^2/2 - \varphi^{-1} = \sqrt{5}/(2\varphi)$ and the half-base is $\varphi\sin(\pi/5)$, so the base angles have tangent $\sqrt{5}/(2\varphi^2\sin(\pi/5))$. This is $\tan(\pi/5) = 2\sin(\pi/5)/\varphi$, because $4\varphi\sin^2(\pi/5) = \varphi(3 - \varphi) = 2\varphi - 1 = \sqrt{5}$. In the third, $A_{k+1}$ lies on the perpendicular bisector of $B_kB_{k+1}$, whose midpoint is at distance $\varphi^{-1}\cos(\pi/5) = \tfrac12$; the height is $\varphi - \tfrac12 = \sqrt{5}/2$, the half-base $\varphi^{-1}\sin(\pi/5)$, and the tangent $\sqrt{5}\,\varphi/(2\sin(\pi/5))$ equals $\tan(2\pi/5) = 2\varphi^2\sin(\pi/5)$ by the same identity.

\begin{figure}[htbp]
\centering
\includegraphics{figura2.pdf}
\caption{The regular ideal icosahedron seen from its vertex $N$, sent to $\infty$, drawn to scale from the coordinates above: the pentagon $A_0\cdots A_4$ on the circle of radius $\varphi$, the pentagon $B_0\cdots B_4$ on the circle of radius $\varphi^{-1}$, rotated by $\pi/5$, and $S$ at $0$. By Fact~M, $\VI$ is the sum of $\Lob$ over the 45 angles of the fifteen triangles, which are of three kinds (three shades); one triangle of each kind carries its angles.}
\end{figure}

Summing, $\VI = 15\Lob(\pi/5) + 10\Lob(2\pi/5) + 10\Lob(3\pi/10)$. Duplication at $x = 3\pi/10$ gives $\Lob(3\pi/5) = 2\Lob(3\pi/10) + 2\Lob(4\pi/5)$, that is, $\Lob(3\pi/10) = \Lob(\pi/5) - \tfrac12\Lob(2\pi/5)$. Hence $\VI = 25\Lob(\pi/5) + 5\Lob(2\pi/5)$, and the second form follows from $\Lob(x) = \tfrac12\Cl_2(2x)$.

\runin{A second proof of the geometric form.} By Fact~O, the icosahedron $\{3, 5\}$, with dihedral angle $3\pi/5$, is the union of $2\cdot 3\cdot 20 = 120$ orthoschemes with essential angles $(\pi/3, \pi/5, 3\pi/10)$, and $\pi/5 + 3\pi/10 = \pi/2$. Fact~O with $a_1 = \pi/3$ and $a_3 = 3\pi/10$ gives the volume $\tfrac14[2\Lob(\pi/5) - \Lob(\pi/30) - \Lob(11\pi/30)]$, since $\Lob(19\pi/30) = -\Lob(11\pi/30)$. Triplication at $x = \pi/30$ and duplication give $\Lob(\pi/30) + \Lob(11\pi/30) = \tfrac13\Lob(\pi/10) + \Lob(3\pi/10)$ and $\Lob(\pi/10) = \tfrac12\Lob(\pi/5) + \Lob(2\pi/5)$. So each orthoscheme has volume $[5\Lob(\pi/5) + \Lob(2\pi/5)]/24$, and the 120 of them give $\VI$ again.

\runin{The form in $L$-values.} The function $j \mapsto \Cl_2(2\pi j/5)$ on $(\ZZ/5\ZZ)^\times$ is odd, so in its expansion in the four characters of this group only the odd ones, $\chi$ and $\bar\chi$, occur:
\[
\Cl_2(2\pi j/5) = \tfrac14 [\chi(j)\, S_\chi + \bar\chi(j)\, S_{\bar\chi}], \qquad S_\psi \coloneqq \sum_{m \bmod 5} \bar\psi(m)\Cl_2(2\pi m/5).
\]
Both $\chi$ and $\bar\chi$ are primitive (5 is prime) and odd. By Lemma~P, $S_\chi = -i\,\tau(\bar\chi)\, L(2, \chi)$. Since $\tau(\bar\chi) = \chi(-1)\,\bar\tau = -\bar\tau$, we get $S_\chi = w \coloneqq i\,\bar\tau\, L(2, \chi)$, and $S_{\bar\chi} = \bar w$, since $\Cl_2$ is real-valued. Hence $\Cl_2(2\pi j/5) = \tfrac12\Real[\chi(j)\, w]$, so $\Lob(\pi/5) = \tfrac14\Real w$ and $\Lob(2\pi/5) = \tfrac14\Real(iw) = -\tfrac14\Imag w$, and
\[
\VI = (25/4)\Real w - (5/4)\Imag w = (5/4)\Real[(5 + i)\, w] = -(5/4)\Real[(1 - 5i)\,\bar\tau\, L(2, \chi)].
\]
Writing $\Real u = (u + \bar u)/2$ gives the last form in Theorem~1. \qed

\subsection{The dodecahedron}

\runin{The first equality} \cite{DK}. The dodecahedron $\{5, 3\}$, with dihedral angle $\pi/3$, is the union of $2\cdot 5\cdot 12 = 120$ orthoschemes $[5, 3, 6]$, with essential angles $(\pi/5, \pi/3, \pi/6)$, and $\pi/3 + \pi/6 = \pi/2$. Fact~O with $a_1 = \pi/5$ and $a_3 = \pi/6$ gives each of them the volume $\tfrac14[\Lob(11\pi/30) - \Lob(\pi/30) + 2\Lob(\pi/3)]$, which is formula (2--7) of \cite{DK}, $\approx 0.171502$. Since $\Lob(\pi/3) = G/3$, the total is $20G + 30[\Lob(11\pi/30) - \Lob(\pi/30)]$.

\runin{The form in $L$-values.} \emph{Step 1.} From the series of $\Lob$ and $\sin A - \sin B = 2\cos((A + B)/2)\sin((A - B)/2)$,
\[
\Lob(11\pi/30) - \Lob(\pi/30) = \sum_{n\geq 1} a(n)/n^2, \qquad a(n) = \cos(2\pi n/5)\sin(\pi n/3).
\]
\emph{Step 2.} For every integer $n$,
\begin{gather*}
\sin(\pi n/3) = (\sqrt{3}/2)\,\chi_{-3}(n)\,(-1)^{n+1},\\
\cos(2\pi n/5) = -\tfrac14 + (\sqrt{5}/4)\,\chi_5(n) + (5/4)\cdot[5 \mid n],
\end{gather*}
where $[5 \mid n]$ is 1 if 5 divides $n$ and 0 otherwise. Both sides are periodic in $n$, with periods 6 and~5, so each identity is a finite check on one period ($n = 1, \ldots, 6$ and $n = 1, \ldots, 5$); the script of \S9 also checks their product exactly. Moreover $\chi_{-3}\chi_5 = \chi_{-15}$, by the multiplicativity of the Kronecker symbol and quadratic reciprocity (both sides have period~15).

\emph{Step 3.} For a Dirichlet character $\psi$, $\sum_n \psi(n)(-1)^{n+1}n^{-2} = (1 - \psi(2)/2)\, L(2, \psi)$, because the even $n$ contribute $(\psi(2)/4)\, L(2, \psi)$ to $L(2, \psi)$. With $\chi_{-3}(2) = -1$, $\chi_{-15}(2) = 1$ and $\chi_{-3}(5) = -1$, and since $(-1)^{5m+1} = (-1)^{m+1}$, the three terms $-\tfrac14$, $(\sqrt{5}/4)\,\chi_5(n)$ and $(5/4)\cdot[5 \mid n]$ of $\cos(2\pi n/5)$ contribute, respectively,
\begin{gather*}
-(\sqrt{3}/8)(3/2)\, L(2, \chi_{-3}) = -(3\sqrt{3}/16)\, L(2, \chi_{-3}),\\
(\sqrt{15}/8)(1/2)\, L(2, \chi_{-15}) = (\sqrt{15}/16)\, L(2, \chi_{-15}),\\
(5\sqrt{3}/8)(1/25)\,\chi_{-3}(5)(3/2)\, L(2, \chi_{-3}) = -(3\sqrt{3}/80)\, L(2, \chi_{-3}).
\end{gather*}
\emph{Step 4.} Summing, and using $G = (3\sqrt{3}/4)\, L(2, \chi_{-3})$ (\S3),
\begin{align*}
\Lob(11\pi/30) - \Lob(\pi/30) &= -(9\sqrt{3}/40)\, L(2, \chi_{-3}) + (\sqrt{15}/16)\, L(2, \chi_{-15})\\
&= -(3/10)\, G + (\sqrt{15}/16)\, L(2, \chi_{-15}),
\end{align*}
and $\VD = 20G - 9G + (15\sqrt{15}/8)\, L(2, \chi_{-15})$. \qed

\subsection{The tetrahedron, the octahedron and the cube}

With a vertex at $\infty$, the regular ideal tetrahedron is the region over an equilateral triangle, of volume $3\Lob(\pi/3) = G$ by Fact~M, and $G = (3\sqrt{3}/4)\, L(2, \chi_{-3})$ (\S3). For the octahedron, with a vertex at $\infty$, the four neighbours form a square and the opposite vertex goes to its centre; the four lower faces project to right isosceles triangles, and the volume is $4[\Lob(\pi/2) + 2\Lob(\pi/4)] = 8\Lob(\pi/4) = 4K = 3.66386\,23767\,08876\,06021\ldots$ \cite[\S7.2]{Mil}. Equivalently, by Fact~O the octahedron is 48 copies of $[3, 4, 4]$, each of volume $\Lob(\pi/4)/6$, which is formula (2--6) of \cite{DK}.

For the cube, the four alternate vertices span a regular ideal tetrahedron, and the cube is the union of it and four corners, each spanned by a vertex $v$ and its three neighbours. At an edge $va$ of a corner, the two faces of the corner through $va$ lie in the two faces of the cube at $va$, so the corner has dihedral angle $\pi/3$, the dihedral angle of the cube, at each of its three edges through $v$. An ideal tetrahedron has equal dihedral angles at opposite edges, so all six angles of the corner are $\pi/3$, and the corner is regular. Hence $\VC = 5G = 5.07470\,80320\,48268\,12510\ldots$. Fact~O gives the same: the cube is 48 copies of $[4, 3, 6]$, each of volume $\tfrac14[\Lob(5\pi/12) - \Lob(\pi/12) + 2\Lob(\pi/3)] = 5G/48$, since $\Lob(\pi/12) - \Lob(5\pi/12) = \tfrac12\Lob(\pi/6) = G/4$ by duplication.

\section{Two elementary facts}

\subsection{Two tetrahedra}

\begin{statement}{Proposition 4}[two tetrahedra]
Let $T$ be a regular ideal tetrahedron, $S$ one of its vertices, and $R$ the rotation by $\pi/3$ about the geodesic through $S$ and the centre of the face opposite $S$. Then $T \cap R(T)$ is a pyramid with ideal apex $S$ over a regular hexagon, with dihedral angles $\pi/3$ at the six edges of the base and $2\pi/3$ at the six lateral edges, and
\[
\vol(T \cap R(T)) = G/2 = 0.50747\,08032\,04826\,81251\ldots
\]
\end{statement}

\runin{The shape.} $T$ is the cone from $S$ over the face $\Delta$ opposite $S$, and $R(T)$ is the cone from $S$ over $R(\Delta)$, which lies in the same plane $\Pi$ because $R$ preserves $\Pi$. Since each geodesic from $S$ meets $\Pi$ at most once, $T \cap R(T)$ is the cone from $S$ over the hexagon $H = \Delta \cap R(\Delta)$. The sides of $H$ lie on lines of the edges of $\Delta$ or of $R(\Delta)$, so the dihedral angles at the base are those of $T$, $\pi/3$. The link of $S$ is the intersection of two equilateral triangles rotated by $\pi/3$, a regular hexagon, so the lateral dihedral angles are $2\pi/3$.

\runin{First proof.} Let $Z$ be the centre of $H$, $Y$ the midpoint of a side and $X$ an endpoint of that side. The tetrahedron with $P_0 = S$, $P_1 = Z$, $P_2 = Y$, $P_3 = X$ is an orthoscheme: $SZ$ is orthogonal to $\Pi$, and $YX$ is orthogonal to the plane $SZY$. Its essential angles are $\pi/3$ at $YX$ (a base dihedral angle), $\pi/3$ at $SX$ (half the lateral dihedral angle $2\pi/3$, since the plane $SZX$ is a plane of symmetry) and $\pi/6$ at $SZ$ (half the central angle $\pi/3$ of the hexagon). This is the orthoscheme $[3, 3, 6]$, and by Fact~O its volume is $\tfrac14[\Lob(\pi/2) - \Lob(\pi/6) + 2\Lob(\pi/3)] = \tfrac14[0 - G/2 + 2G/3] = G/24$, which is formula (2--5) of \cite{DK}. The symmetry group of the pyramid, of order 12, divides it into 12 such orthoschemes, so its volume is $G/2$. \qed

The three corners of $T$ outside the pyramid have volume $(G - G/2)/3 = G/6$ each. Each corner is a tetrahedron with two ideal vertices, $S$ and a vertex of $\Delta$, and two vertices of $H$; it has dihedral angle $2\pi/3$ at its edge in $\Pi$ and $\pi/3$ at the other five edges, and its two planes of symmetry cut it into four copies of $[3, 3, 6]$. So $T$ is the union of 24 copies of $[3, 3, 6]$, the pyramid being formed by 12 of them. This is not the decomposition of $T$ into characteristic orthoschemes of Fact~O, whose pieces all have the centre of $T$ as a vertex.

\runin{Second proof} (without Fact~O). Send $S$ to $\infty$ in the upper half-space. Then $T$ is the region above the unit hemisphere over an equilateral triangle inscribed in the unit circle, $R$ is the Euclidean rotation by $\pi/3$ about the vertical axis through $0$, and $T \cap R(T)$ is the region above the same hemisphere over the regular hexagon of inradius $\tfrac12$ (Figure~3(a)). By Fact~M, in polar coordinates over 12 sectors of angle $\pi/6$,
\[
\vol = 12\int_0^{\pi/6}\!\!\int_0^{1/(2\cos\theta)} r\,\mathrm{d}r/(2(1 - r^2))\,\mathrm{d}\theta = -3\int_0^{\pi/6} \log(1 - 1/(4\cos^2\theta))\,\mathrm{d}\theta.
\]
Since $4\cos^2\theta - 1 = \sin 3\theta/\sin\theta$, the integrand is $\log(2\sin 3\theta) - \log(2\sin\theta) - 2\log(2\cos\theta)$. With $\int_0^x \log(2\sin t)\,\mathrm{d}t = -\Lob(x)$, and hence $\int_0^x \log(2\cos t)\,\mathrm{d}t = \Lob(\pi/2 - x)$ (substitute $t \mapsto \pi/2 - t$ and use $\Lob(\pi/2) = 0$), the three terms integrate to $-\Lob(\pi/2)/3 = 0$, $\Lob(\pi/6) = G/2$ and $-2\Lob(\pi/3) = -2G/3$, so the integral is $-G/6$ and the volume is $G/2$. \qed

In this computation each of the 12 sectors is the region over the triangle (centre, midpoint of a side, vertex of the hexagon), which is the orthoscheme of the first proof seen with $S$ at infinity. Over $[0, \pi/3]$, with 6 sectors and the same integrand, the computation gives $T$ itself, of volume $G$. Each of these six sectors lies over a triangle (centre, midpoint of a side, vertex of $\Delta$), so it has two ideal vertices: it is the orthoscheme $[3, 6, 3]$, of volume $\tfrac12\Lob(\pi/3) = G/6$ \cite[\S7.2]{Mil}.

\subsection{Two \texorpdfstring{$n$}{n}-gons}

\begin{statement}{Proposition 5}[two $n$-gons]
Let $n \geq 3$, let $P$ be a regular ideal $n$-gon in the hyperbolic plane, $P'$ its rotation by $\pi/n$ about its centre, $M = P \cap P'$ and $c = \cos(\pi/n)$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item in the Klein model centred at the centre of $P$, $M$ is the Euclidean regular $2n$-gon with inradius $c$; its vertices are at Euclidean distance $\rho = c/\cos(\pi/2n)$ from the centre;
\item the circumradius $d$ of $M$, the hyperbolic distance from its centre to its vertices, satisfies $e^{2d} = \cot(\pi/4n)\cot(3\pi/4n)$;
\item the interior angles $\beta$ of $M$ satisfy $\cos\beta = -c/(1 + c)$, equivalently $\cos(\beta/2) = 1/(2\cos(\pi/2n))$;
\item the sides of $M$ have length $\log(1 + 2\cos(\pi/n)) = 2\log\tan(\beta/2)$;
\item the area of $M$ is $(2n - 2)\pi - 2n\beta$;
\item $\beta/\pi$ is irrational;
\item the algebraic integer $e^{\mathrm{side}} = 1 + 2\cos(\pi/n)$ of $\QQ(\cos(\pi/n))$ is a unit of its ring of integers if and only if $n$ is not of the form $3\cdot 2^k$ ($k \geq 0$); for $n = 3\cdot 2^k$ its norm to $\QQ$ is $\pm 2$.
\end{enumerate}
\end{statement}

\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
{\boldmath$n$} & {\boldmath$\cos\beta$} & {\boldmath$\beta$} & \textbf{side} & \textbf{area}\\
\midrule
3 & $-1/3$ & $109.47^\circ$ & $\log 2$ & 1.10257\\
\midrule
4 & $1 - \sqrt{2}$ & $114.47^\circ$ & $\log(1 + \sqrt{2})$ & 2.86656\\
\midrule
5 & $-1/\sqrt{5}$ & $116.57^\circ$ & $2\log\varphi$ & 4.78830\\
\midrule
6 & $3 - 2\sqrt{3}$ & $117.65^\circ$ & $\log(1 + \sqrt{3})$ & 6.77493\\
\midrule
$n \to \infty$ & $\to -1/2$ & $\to 120^\circ$ & $\to \log 3$ & $\sim 2\pi n/3$\\
\bottomrule
\end{tabular}
\end{center}
(Decimals rounded.) The hexagon $H$ of Proposition~4 is the case $n = 3$: its sides have length $\log 2$.

\begin{figure}[htbp]
\centering
\includegraphics{figura3.pdf}
\caption{(a) Proposition~4 seen with $S$ at $\infty$: the face $\Delta$ (an equilateral triangle inscribed in the unit circle) and $R(\Delta)$, the hexagon $H$ of inradius $\tfrac12$ (shaded), the three corners of $T$ outside the pyramid, and one of the twelve sectors $[3, 3, 6]$ (darker), over the triangle $ZYX$. (b) Proposition~5 for $n = 5$ in the Klein disc: the regular ideal pentagons $P$ and $P'$ and their intersection $M$ (shaded), a Euclidean regular decagon with inradius $c = \cos(\pi/5)$; its vertices are at Euclidean distance $\rho$ from the centre. Both panels are drawn to scale from computed coordinates.}
\end{figure}

\emph{Proof.} (a) Each side of a regular ideal $n$-gon inscribed in the unit circle of the Klein model is a chord at Euclidean distance $c = \cos(\pi/n)$ from the centre. The outward unit normals of the sides of $P$ and $P'$ together are $u_j = e^{ij\pi/n}$, $j = 0, \ldots, 2n - 1$, up to a rotation, so $M = \{x : x\cdot u_j \leq c \text{ for all } j\}$ is the Euclidean regular $2n$-gon with inradius $c$, with vertices on the bisectors at distance $\rho = c/\cos(\pi/2n) < 1$, so they are points of the hyperbolic plane (Figure~3(b)). Geodesics are chords in the Klein model, so $M$ is a hyperbolic polygon with these vertices.

(b) A point at Euclidean distance $\rho$ from the centre of the Klein model is at hyperbolic distance $\artanh\rho$, so $e^{2d} = (1 + \rho)/(1 - \rho) = (\cos(\pi/2n) + \cos(\pi/n))/(\cos(\pi/2n) - \cos(\pi/n)) = \cot(\pi/4n)\cot(3\pi/4n)$, by the sum-to-product formulas.

(c) In the hyperboloid model with $\langle (t, y), (s, z)\rangle = -ts + y\cdot z$, the half-plane $\{x\cdot u \leq c\}$ of the Klein disc is $\{\langle X, N\rangle \leq 0\}$ with $N = (c, u)$ and $\langle N, N\rangle = 1 - c^2$. The interior angle $\theta$ between two sides with outward normals $N_1$, $N_2$ satisfies $\cos\theta = -\langle N_1, N_2\rangle/(\lvert N_1\rvert\,\lvert N_2\rvert)$ \cite[Ch.~3]{Rat}. At a vertex of $M$, $u_1\cdot u_2 = \cos(\pi/n) = c$, so $\cos\beta = -(c - c^2)/(1 - c^2) = -c/(1 + c)$. Then $\cos^2(\beta/2) = (1 + \cos\beta)/2 = 1/(2(1 + c)) = 1/(4\cos^2(\pi/2n))$, and $\beta/2$ is acute.

(d) Two adjacent vertices $x$, $y$ are at Euclidean distance $\rho$ from the centre, at an angle $\pi/n$, so $x\cdot y = \rho^2c$, and $\rho^2 = 2c^2/(1 + c)$. The side length $\ell$ of $M$ is given by the Klein distance formula: $\cosh\ell = (1 - x\cdot y)/\sqrt{(1 - \lvert x\rvert^2)(1 - \lvert y\rvert^2)} = (1 - \rho^2c)/(1 - \rho^2) = (1 + c - 2c^3)/((1 - c)(1 + 2c)) = (1 + 2c + 2c^2)/(1 + 2c)$, because $1 + c - 2c^3 = (1 - c)(1 + 2c + 2c^2)$. This is $\cosh(\log(1 + 2c))$, since $((1 + 2c) + (1 + 2c)^{-1})/2 = (1 + 2c + 2c^2)/(1 + 2c)$. Finally, by (c), $\tan^2(\beta/2) = 1/\cos^2(\beta/2) - 1 = 4\cos^2(\pi/2n) - 1 = 1 + 2c$, and $\tan(\beta/2) > 0$.

(e) Gauss--Bonnet for a geodesic $2n$-gon in curvature $-1$.

(f) If $\beta/\pi$ were rational, $2\cos\beta$ would be an algebraic integer whose conjugates all lie in $[-2, 2]$ \cite{Leh}. Now $2\cos\beta = -2c/(1 + c)$ lies in $\QQ(c)$, whose embeddings send $c$ to $\cos(k\pi/n)$ with $k$ prime to $2n$. For $n = 3$ and $n = 5$, $2\cos\beta$ is $-2/3$ and $-2/\sqrt{5}$, which are not algebraic integers. For even $n \geq 4$, take $k = n - 1$: the conjugate $2\cos(\pi/n)/(1 - \cos(\pi/n))$ exceeds 2, because $\cos(\pi/n) > \tfrac12$. For odd $n \geq 7$, take $k = n - 2$: the conjugate $2\cos(2\pi/n)/(1 - \cos(2\pi/n))$ exceeds 2, because $\cos(2\pi/n) > \tfrac12$.

(g) Let $\omega = e^{i\pi/n}$, of order $2n$. Then $1 + 2c = 1 + \omega + \omega^{-1} = \omega^{-1}(1 - \omega^3)/(1 - \omega)$, an algebraic integer, and it is a unit of the ring of integers of $\QQ(c)$ if and only if it is a unit of $\ZZ[\omega]$. Take norms from $\QQ(\omega)$ to $\QQ$. For a primitive $m$-th root of unity $\omega_m \in \QQ(\omega)$, $m \geq 2$, the norm of $1 - \omega_m$ is $\Phi_m(1)^e$, where $e = [\QQ(\omega) : \QQ(\omega_m)]$, and $\Phi_m(1)$ is $p$ if $m$ is a power of a prime $p$ and 1 otherwise \cite[Ch.~2]{Was}. If $3 \nmid n$, then $\omega^3$ is again a primitive $2n$-th root of unity, the two norms are equal, and $1 + 2c$ has norm $\pm 1$. If $3 \mid n$, then $2n$ is not a prime power, so $1 - \omega$ has norm 1, while $\omega^3$ has order $2n/3$, which is a power of a prime (of 2) exactly when $n = 3\cdot 2^k$. In that case the norm of $1 - \omega^3$ is $2^2 = 4$, since $[\QQ(\omega) : \QQ(\omega^3)] = 2$; as $[\QQ(\omega) : \QQ(c)] = 2$, the norm of $1 + 2c$ from $\QQ(c)$ to $\QQ$ is $\pm 2$, so $1 + 2c$ is not a unit. Otherwise it is a unit. \qed

\runin{Two readings of the side.} First, $e^{\mathrm{side}} = 1 + 2c = 4\cos^2(\pi/2n) - 1 = \sin(3\pi/2n)/\sin(\pi/2n)$: it is the function $4\cos^2\theta - 1 = \sin 3\theta/\sin\theta$ of the second proof of Proposition~4, at $\theta = \pi/2n$. Second, the proof of (g) writes it as $\omega^{-1}(1 - \omega^3)/(1 - \omega)$, a quotient of the type from which cyclotomic units are built \cite[Ch.~8]{Was}, and (g) says exactly when it is a unit. For $n = 4$ and $n = 5$, where $\QQ(c)$ is $\QQ(\sqrt{2})$ and $\QQ(\sqrt{5})$, the sides in the table are $\log(1 + \sqrt{2})$ and $2\log\varphi = \log\varphi^2$: the logarithm of the fundamental unit $1 + \sqrt{2}$ of $\QQ(\sqrt{2})$, and of the square of the fundamental unit $\varphi$ of $\QQ(\sqrt{5})$. For $n = 3$ and $n = 6$, of the form $3\cdot 2^k$, $e^{\mathrm{side}}$ is 2 and $1 + \sqrt{3}$, of norms 2 and $-2$.

\runin{Remark 5.3} (the cases $n = 3$ and $n = 5$ of Proposition~5; a reading). By the spherical law of cosines, the equilateral spherical triangle with side $a$ has angle $A(a)$ with $\cos A(a) = \cos a/(1 + \cos a)$, so Proposition~5(c) says $\beta = \pi - A(\pi/n)$; and $A(a)$ is the dihedral angle of a solid corner whose three face angles equal $a$. For $n = 3$ this corner is that of the Euclidean regular tetrahedron, so $\beta = \pi - \arccos(1/3) = \arccos(-1/3)$, the dihedral angle of the Euclidean regular octahedron. For $n = 5$ the corner, with face angles $\pi/5$, is that of the great stellated dodecahedron $\{5/2, 3\}$, whose faces lie in the face planes of the regular dodecahedron, and $\beta = \arccos(-1/\sqrt{5})$ is the dihedral angle of the Euclidean regular dodecahedron. Algebraically, for $n = 3, 4, 5$, $\beta$ equals the dihedral angle of the Euclidean solid $\{n, 3\}$ if and only if $c/(1 + c) = C/(1 - C)$ with $C = \cos(2\pi/n)$, that is, $\cos(3\pi/n) = -\cos(2\pi/n)$, which holds only for $n = 5$; there it is the identity $\cos(\pi/5) - \cos(2\pi/5) = 2\cos(\pi/5)\cos(2\pi/5) = \tfrac12$. These are coincidences of angles between different objects (the ideal dodecahedron of Theorem~2 has dihedral angle $\pi/3$), and we know no geometric mechanism behind them.

\section{Proof of Theorem 3}

\begin{statement}{Lemma 6.1}
The characters $\chi_{-3}$, $\chi_{-4}$, $\chi_{-15}$, $\chi$, $\bar\chi$ are primitive, odd, non-trivial and pairwise distinct.
\end{statement}
\emph{Proof.} A non-trivial character modulo a prime is primitive ($\chi_{-3}$, $\chi$, $\bar\chi$). The non-trivial character modulo~4 does not factor through $\ZZ/2\ZZ$, which has only the trivial character. A product of primitive characters of coprime conductors is primitive, of conductor the product, so $\chi_{-15} = \chi_{-3}\chi_5$ is primitive. The values at $-1$, computed at $N - 1$, are $\chi_{-3}(2) = \chi_{-4}(3) = \chi_{-15}(14) = \chi(4) = \bar\chi(4) = -1$. The conductors 3, 4, 15, 5 are distinct, and $\chi(2) = i \neq -i = \bar\chi(2)$. \qed

\begin{statement}{Lemma 6.2}[unconditional]
With $x_1, \ldots, x_5 = L(2, \chi_{-3})$, $L(2, \chi_{-4})$, $L(2, \chi_{-15})$, $L(2, \chi)$, $L(2, \bar\chi)$:
\begin{center}
\upshape
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{solid} & \textbf{volume} & \textbf{as a linear form}\\
\midrule
tetrahedron & $G = 3\Lob(\pi/3)$ & $(3\sqrt{3}/4)\, x_1$\\
\midrule
octahedron & $8\Lob(\pi/4) = 4K$ & $4x_2$\\
\midrule
cube & $5G$ & $(15\sqrt{3}/4)\, x_1$\\
\midrule
dodecahedron & Theorem~2 & $(33\sqrt{3}/4)\, x_1 + (15\sqrt{15}/8)\, x_3$\\
\midrule
icosahedron & Theorem~1 & $fx_4 + \bar fx_5$, \ $f = -(5/8)(1 - 5i)\,\bar\tau$\\
\bottomrule
\end{tabular}
\end{center}
\end{statement}
\emph{Proof.} The first three rows are \S4.3, and the last two are Theorems 2 and~1. \qed

\runin{Proof of Theorem 3.} (i) By Lemma~6.2, $(\VT, \VO, \VD, \VI, x_5) = A(x_1, \ldots, x_5)$, where $A$ is the $5 \times 5$ matrix whose rows are the four linear forms and $(0, 0, 0, 0, 1)$. Its entries are algebraic and $\det A = (3\sqrt{3}/4)\cdot 4\cdot (15\sqrt{15}/8)\cdot f \neq 0$, since $\tau \neq 0$. An invertible linear substitution over $F$ preserves algebraic independence over $F$, so $(\mathrm{H}_F)$ gives (i).

(ii) Since $\pi$ is algebraic over $F$, $(\mathrm{H}_F)$ implies $(\mathrm{H}_{F(\pi)})$ (transcendence degree does not change under algebraic extensions), and (i) over $F(\pi)$ shows that $\VT$, $\VO$, $\VD$, $\VI$ are algebraically independent over $\Qbar(\pi)$. As $\pi$ is transcendental (Lindemann), $\pi$, $\VT$, $\VO$, $\VD$, $\VI$ are algebraically independent over $\Qbar$.

The relation $\VC = 5\VT$ is \S4.3, and the statement about the ideal of relations follows from (i) by substituting $5X_{\mathrm{T}}$ for $X_{\mathrm{C}}$. \qed

\runin{Where the condition enters.} Only through $(\mathrm{H}_F)$, for five numbers, which is much less than Theorem~A; Theorem~3 would follow equally from any other proof of $(\mathrm{H}_F)$. Everything else (the five linear forms, the properties of the characters, the linear algebra) is proved here. Unconditionally, we do not know a proof that $\VI$ is irrational, and, to our knowledge, not even that $\VO/\VT = 4K/G$ is irrational, which is an instance of Milnor's conjecture on the rational independence of the values of $\Lob$ \cite[\S7.1]{Mil}.

\section{Remarks: Bianchi orbifolds and the second complex place}

The figure-eight knot complement is the union of two regular ideal tetrahedra, of volume $2G = 2.02988\,32128\,19307\,25004\ldots$, and the Whitehead link complement is one regular ideal octahedron \cite[\S7.2]{Mil}. The two dodecahedral knots of Aitchison and Rubinstein \cite{AR} have complements made of two regular ideal dodecahedra, of volume $2\VD = 41.16039\,87077\,99987\,25600\ldots$ (see also \cite[\S9]{NR} and \cite{Hof}). Under Theorem~A, these three volumes, together with $\pi$, are algebraically independent over $\Qbar$ (Theorem~3(ii)). The icosahedron does not appear in this way: its dihedral angle $3\pi/5$ is not a submultiple of $2\pi$, so regular ideal icosahedra do not fit together around an edge.

\runin{7.1 Bianchi orbifolds} (equalities of numbers). For a negative fundamental discriminant $D$, with $O_D$ the ring of integers of $\QQ(\sqrt{D})$, Humbert's formula gives the volume of the Bianchi orbifold $\HH^3/\PSL(2, O_D)$ as $v(D) = \lvert D\rvert^{3/2} L(2, \chi_D)/24$ \cite[Thm.~7.4.1]{Mil}, \cite[\S11.1]{MR}. Thus $v(-3) = G/6$, $v(-4) = K/3$ and $v(-15) = 3.13861\,38944\,64601\,25092\ldots$, and
\[
\VT = 6v(-3), \qquad \VC = 30v(-3), \qquad \VO = 12v(-4), \qquad \VD = 66v(-3) + 3v(-15).
\]
These are equalities of numbers. Whether the last one reflects a decomposition is the subject of Remark~7.3.

\runin{7.2 The field of the dodecahedron.} Neumann and Reid compute the invariant trace field of the rotation subgroup $[5, 3, 6]^+$ of the reflection group $[5, 3, 6]$ (in their notation, $\Gamma^+$, with $\Gamma$ the tetrahedral group of $\mathrm{T}[5, 2, 2; 2, 3, 6]$): it is $\QQ(\sqrt{-3}, \sqrt{5})$ \cite[\S9 and \S10.1]{NR}. By \cite[Cor.~2.3]{NR} it is also the trace field of the groups of the two dodecahedral knots of \cite{AR}, whose complements are tessellated by regular ideal dodecahedra, and it is a commensurability invariant \cite[Thm.~2.1]{NR}, \cite[Ch.~3]{MR}. Let $k = \QQ(\sqrt{-3}, \sqrt{5})$. The characters of $\Gal(k/\QQ)$ are $1$, $\chi_5$, $\chi_{-3}$ and $\chi_{-15}$, and the odd ones, $\chi_{-3}$ and $\chi_{-15}$, are the two characters of Theorem~2. The field $k$ has two complex places: the inclusion and $\sigma$, the automorphism of $k$ fixing $\sqrt{-3}$ with $\sigma(\sqrt{5}) = -\sqrt{5}$. Let $\mathcal{D}$ be the Bloch--Wigner dilogarithm, $\mathcal{D}(z) = \Imag\Li_2(z) + \arg(1 - z)\log\lvert z\rvert$ \cite{Zag07}. For a class $\sum_j n_j[z_j]$ in the pre-Bloch group $\mathcal{P}(k)\otimes\QQ$ and an embedding $g$ of $k$, its regulator at $g$ is $\sum_j n_j\,\mathcal{D}(g(z_j))$, written $\reg_g$; for the Bloch invariant of a hyperbolic 3-manifold or orbifold \cite{NY}, the regulator at the inclusion is the volume. Let $\xi_{-3}$ and $\xi_{-15}$ be the Bloch invariants of the Bianchi orbifolds of discriminants $-3$ and $-15$, which lie in $B(\QQ(\sqrt{-3}))\otimes\QQ$ and $B(\QQ(\sqrt{-15}))\otimes\QQ$ \cite{NY}, mapped into the Bloch group $B(k)\otimes\QQ$. Their regulators at the inclusion and at $\sigma$ are $(v(-3), v(-3))$ and $(v(-15), -v(-15))$, since $\sigma$ is the identity on $\QQ(\sqrt{-3})$ and acts on $\QQ(\sqrt{-15})$ as complex conjugation, which changes the sign of $\mathcal{D}$. By the theorems of Borel \cite{Bor} and Suslin \cite{Sus}, $B(k)\otimes\QQ$ has dimension 2, the number of complex places of $k$, and the regulator $(\reg_{\mathrm{id}}, \reg_\sigma)$ is injective on it; as the regulators of $\xi_{-3}$ and $\xi_{-15}$ are independent, these two classes form a basis, and the volumes of all elements of $B(k)\otimes\QQ$ lie in $\QQ v(-3) + \QQ v(-15)$. Theorem~2 is an instance, with explicit coefficients, and its proof does not use these theorems. As an aside, $k$ is the Hilbert class field of $\QQ(\sqrt{-15})$, which has class number 2 (genus theory; \cite{Cox}).

\runin{7.3 The dodecahedron at the second complex place} (\estado{numerical} identity). The cone from one ideal vertex divides the regular ideal dodecahedron into 27 ideal tetrahedra (nine pentagons not containing the vertex, three triangles each). Their shapes (cross-ratios) $z_j$ lie in $k$: the vertices of the Euclidean dodecahedron inscribed in the unit sphere have coordinates in $\QQ(\sqrt{5})/\sqrt{3}$, and an exact computation in $\QQ(\sqrt{3}, \sqrt{5}, i)$ shows that each $z_j$ is fixed by the automorphism $\sqrt{3} \mapsto -\sqrt{3}$, $i \mapsto -i$, whose fixed field is $k$. With the orientation of the cone, $\mathcal{D}(z_j) > 0$ for every $j$, and $\sum_j \mathcal{D}(z_j) = \VD$, since the ideal tetrahedron of shape $z$ has volume $\mathcal{D}(z)$ \cite{Zag07}. For the cones from two different vertices, the regulator at $\sigma$ of the cone class $\sum_j [z_j]$ is
\begin{align*}
\sum_j \mathcal{D}(\sigma(z_j)) &= 11G - (15\sqrt{15}/8)\, L(2, \chi_{-15}) = 66v(-3) - 3v(-15)\\
&= 1.74851\,59871\,12386\,12246\,30966\,16435\,24756\ldots
\end{align*}
to 80 digits, the working precision. This is Theorem~2 with the sign of the $\chi_{-15}$ term changed, as expected: $\sigma$ fixes $\sqrt{-3}$ and sends $\sqrt{-15}$ to $-\sqrt{-15}$. The number on the right is, exactly, 120 times the expression of Fact~O evaluated formally at the angles $(3\pi/5, \pi/3, \pi/6)$, and what the computation of \S4.2 gives with $\cos(4\pi n/5)$ in place of $\cos(2\pi n/5)$, since $\sigma(\cos(\pi/5)) = \cos(3\pi/5)$ and $\sigma(\cos(2\pi/5)) = \cos(4\pi/5)$. \textbf{\boldmath What we have not proved is that $\sum_j \mathcal{D}(\sigma(z_j))$, computed from the exact shapes, equals it;} this identity is numerical.

\emph{Consequences, conditional.} Let $\beta_{\mathrm{D}}$ be the class of the dodecahedron, half the Bloch invariant \cite{NY} of a dodecahedral knot complement. It lies in $B(k)\otimes\QQ$ because the Bloch invariant lies in the Bloch group of the invariant trace field \cite{NY} and that field is $k$ (Remark~7.2), not because of the computation of the shapes; and $\reg_{\mathrm{id}}(\beta_{\mathrm{D}}) = \VD$. If $\beta_{\mathrm{D}}$ is represented in $\mathcal{P}(k)\otimes\QQ$ by the cone class $\sum_j [z_j]$, up to classes of real elements of $k$ (which have zero regulator at both places), then $\reg_\sigma(\beta_{\mathrm{D}})$ is the sum above; we expect this but have not written it out. By \cite{Bor} and \cite{Sus} (Remark~7.2), $\beta_{\mathrm{D}} = p\xi_{-3} + q\xi_{-15}$ with $p, q \in \QQ$. Then $p = 66$ and $q = 3$ follow in either of two ways: (a) from the identity above, if it holds exactly and the cone class represents $\beta_{\mathrm{D}}$ as just said; or (b) from Theorem~A, using the inclusion alone, since Theorem~A implies that $G$ and $\sqrt{15}\, L(2, \chi_{-15})$ are linearly independent over $\QQ$. Through the work of Dupont and Sah \cite{DS}, which relates the scissors congruence group of hyperbolic space to the Bloch group of $\CC$, this would say that the regular ideal dodecahedron and the formal combination of 66 fundamental domains of $\PSL(2, O_{-3})$ and 3 of $\PSL(2, O_{-15})$ have the same class in the scissors congruence group, tensored with $\QQ$. This is not an explicit decomposition. We rely on \cite{Bor}, \cite{Sus}, \cite{NY}, \cite{NR} and \cite{DS} as stated there, and have not checked them in the precise form needed here.

\runin{7.4 The icosahedron at its second complex place} (exact). The shapes $z_j$ of the fifteen tetrahedra of \S4.1, taken in the upper half-plane, lie in $\QQ(\zeta_5)$, whose two complex places are the inclusion and $\sigma'\colon \zeta_5 \mapsto \zeta_5^2$. The ideal tetrahedron $(\infty, 0, 1, z)$ has volume $\mathcal{D}(z)$ \cite{Zag07}, so for non-real $z$ Fact~M gives
\[
\mathcal{D}(z) = \tfrac12[\mathcal{D}(z/\bar z) + \mathcal{D}((1 - \bar z)/(1 - z)) + \mathcal{D}(\bar z(1 - z)/(z(1 - \bar z)))],
\]
where the three arguments are $e^{2i\alpha}$, $e^{2i\beta}$, $e^{2i\gamma}$ for the angles $\alpha, \beta, \gamma$ of the triangle $(0, 1, z)$, and $\mathcal{D}(e^{i\theta}) = \Cl_2(\theta)$ (for $z$ in the lower half-plane both sides change sign). Since $\Gal(\QQ(\zeta_5)/\QQ)$ is abelian, $\sigma'$ commutes with complex conjugation, so the three arguments for $\sigma'(z)$ are the images under $\sigma'$ of those for $z$. They are tenth roots of unity, and $\sigma'(e^{i\pi/5}) = e^{7i\pi/5}$. Hence, summing $\Lob(7\alpha)$ over the 45 angles of the table in \S4.1,
\begin{align*}
\reg_{\sigma'}(\beta_{\mathrm{I}}) \coloneqq \sum_j \mathcal{D}(\sigma'(z_j)) &= 25\Lob(2\pi/5) - 5\Lob(\pi/5) = (5/2)[5\Cl_2(4\pi/5) - \Cl_2(2\pi/5)]\\
&= 2.82008\,60515\,20562\,04556\ldots,
\end{align*}
exactly. Let $\beta_{\mathrm{I}} = \sum_j [z_j]$ in the pre-Bloch group $\mathcal{P}(k')\otimes\QQ$ of a finite abelian extension $k'$ of $\QQ$ containing $\QQ(\zeta_5)$; $\mathcal{D}$ is well defined on $\mathcal{P}$ because it satisfies the five-term relation \cite{Zag07}. The function $g \mapsto \sum_j \mathcal{D}(g(z_j))$ on $\Gal(k'/\QQ)$ factors through $\Gal(\QQ(\zeta_5)/\QQ) \cong (\ZZ/5\ZZ)^\times$, where it takes the values $\VI$, $\reg_{\sigma'}(\beta_{\mathrm{I}})$, $-\reg_{\sigma'}(\beta_{\mathrm{I}})$, $-\VI$ at $a = 1, 2, 3, 4$; its component along $\chi$ is proportional to $2\VI - 2i\reg_{\sigma'}(\beta_{\mathrm{I}}) \neq 0$. For the Bloch invariant of a Bianchi orbifold of discriminant $D$, with $\QQ(\sqrt{D}) \subseteq k'$, the function is $v(D)\,\chi_D$, which is orthogonal to $\chi$. Hence $\beta_{\mathrm{I}}$ is not a rational combination of Bloch invariants of Bianchi orbifolds. This uses the five-term relation for $\mathcal{D}$ \cite{Zag07} and, on the Bianchi side, the facts from \cite{NY} that the Bloch invariant of a Bianchi orbifold of discriminant $D$ lies in $B(\QQ(\sqrt{D}))\otimes\QQ$ and has regulator $v(D)$ at the inclusion; it is neither numerical nor conditional on Theorem~A. Its translation into ``the regular ideal icosahedron is not stably scissors congruent to a rational combination of fundamental domains of Bianchi groups'' would rely on \cite{DS} and on Suslin's results \cite{Sus}, which we have not checked in the form needed.

\section{What is known and what is not}

\runin{Classical.} The volumes $\VT = 3\Lob(\pi/3)$ and $\VO = 8\Lob(\pi/4)$, as the volumes of the figure-eight knot complement ($2\VT$) and of the Whitehead link complement, are in Milnor's chapter of Thurston's notes \cite[\S7.2]{Mil}, and $G = (3\sqrt{3}/4)\, L(2, \chi_{-3})$ and $K = L(2, \chi_{-4})$ are classical (for instance through Humbert's formula, \cite[\S7.4]{Mil}, \cite[\S11.1]{MR}). We have not found the decomposition of the cube into five regular ideal tetrahedra in print.

\runin{The dodecahedron.} Drewitz and Kellerhals \cite{DK} prove that $\HH^3/[5, 3, 6]$, of volume $\approx 0.171502$, has minimal volume among non-arithmetic cusped hyperbolic 3-orbifolds; their formula (2--7) for it is, after multiplication by 120, the first equality of Theorem~2, and their formulas (2--5) and (2--6) give the orthoschemes $[3, 3, 6]$ and $[3, 4, 4]$ of \S5.1 and \S4.3. Neumann and Reid \cite[\S9--10]{NR} study the dodecahedral knots, with the field $\QQ(\sqrt{-3}, \sqrt{5})$ and the covolume $\approx 0.343003$ of $[5, 3, 6]^+$, twice the volume of $\HH^3/[5, 3, 6]$; we did not find in \cite{DK} or \cite{NR} an expression in $L$-values.

\runin{The icosahedron.} The expression $25\Lob(\pi/5) + 5\Lob(2\pi/5)$ follows from Milnor's method in a few lines; we did not find it printed in this form. Rivin \cite{Riv} studies ideal polyhedra of maximal volume with a given number of vertices. For 12 vertices, Table~1 there lists 13.529628, which agrees with $\VI$ to the six decimals given. Remark~1 there gives $\approx 10.15$, ten times the volume of the regular ideal tetrahedron, for the regular ideal icosahedron, and states that the optimal polyhedron with 12 vertices has a different combinatorial structure. By Theorem~1 the volume of the regular ideal icosahedron equals the number in Table~1 to six decimals. We have not examined the vertex data of \cite{Riv} and draw no conclusion about the optimum; we mention the comparison only to help readers of both texts.

\runin{The forms in $L$-values.} That such volumes are combinations of $L$-values of odd characters of the relevant field, with algebraic coefficients, is what the work of Borel \cite{Bor} and Zagier \cite{Zag} leads one to expect (Remark~7.2). We did not find Theorems 1 and~2 written, after searching the works cited here and the arXiv for the regular ideal dodecahedron and icosahedron together with Dirichlet $L$-values, Dedekind zeta functions and Bloch groups. Borwein and Broadhurst \cite[\S4.9--4.11 and Table~21]{BB} treat ``Platonic'' alternating links, whose diagrams come from the graphs of the Platonic solids; these are different objects, with different fields and volumes. What Theorems 1 and~2 add is the explicit coefficients, with complete proofs; for specialists these computations are probably routine, and the formulas may be known to them.

\runin{Propositions 4 and 5.} By Proposition~4 and its first proof, $T \cap R(T)$ is the union of 12 copies of the orthoscheme $[3, 3, 6]$, half the volume of $T$, and the rest of $T$ is three corners of four copies each (\S5.1); we have not seen this description, nor the second proof. Proposition~5 is elementary hyperbolic trigonometry; we have not seen the side length $\log(1 + 2\cos(\pi/n))$ or the criterion (g) written. We make no claim of priority for any statement of this note.

\runin{Conditional consequences.} Within days of the release of \cite{OAI}, conditional consequences of its theorems for hyperbolic volumes were posted; for instance \cite{Pak}, from other statements of \cite{OAI} together with further assumptions, treats the volumes of twist knots and records consequences for classical questions on hyperbolic volumes. The transcendence of $G$, as a formal corollary of Theorem~A, is in \cite{FdS}. Theorem~3 is a short corollary of the same kind. Its only distinctive point is the icosahedron: its expression is the only one among the five that involves a non-quadratic character, so statements about Bianchi orbifolds or imaginary quadratic fields do not reach it without further input (Remark~7.4).

\section{Numerical verification}

The file \path{contas.py}, deposited with this note, checks every identity stated or used here, with the Python library mpmath \cite{mpm} (version 1.3.0) at 80 significant digits and, for the finite exact identities, with SymPy \cite{Sym} (version 1.14.0). It runs in a few seconds and ends with \texttt{TUDO CONFERE} (``everything checks'') after 520 checks; the names and comments are in Portuguese, the working language of the project. A few independent cross-checks use lower precision: the integrals of Proposition~4 and the computations of Proposition~5 at 50 digits, the direct integrals for the icosahedron at 40 digits, and the area integrals at 25 digits. Where possible the checks take a path independent of the proofs:
\begin{itemize}
\item each of the five volumes is also computed from the coordinates of the Euclidean regular solid, by computing the faces of its convex hull, coning from a vertex and summing the Bloch--Wigner dilogarithm of the cross-ratios (for the cube, the dodecahedron and the icosahedron, from two different apex vertices); this uses neither $\Lob$ nor Facts M and~O;
\item for the icosahedron, the fifteen regions of \S4.1 are also integrated numerically in the upper half-space, without Fact~M;
\item $L$-values are computed from the Hurwitz zeta function, $L(2, \psi) = N^{-2}\sum_{a=1}^{N} \psi(a)\,\zeta(2, a/N)$, not through Clausen's function;
\item the pyramid of Proposition~4 is built as an intersection of half-spaces in the Klein model; its vertices, dihedral angles and orthoscheme angles, and those of the corners of $T$ outside it and of their four pieces, are computed with Lorentz normals, and the integral of the second proof is evaluated numerically;
\item for Proposition~5, the vertices of $M$ are computed as intersections of chords for $n = 3, \ldots, 12$, the area by numerical integration in the Klein model for $n = 3, \ldots, 6$, the criterion (g) through the norms for $n = 3, \ldots, 60$, and (f) through minimal polynomials for $n = 3, \ldots, 12$; the two readings of the side are checked for $n = 3, \ldots, 12$, and the fundamental units by a complete search of the small units of $\ZZ[\sqrt{2}]$ and $\ZZ[\varphi]$;
\item the characters are checked by brute force (multiplicativity, primitivity, parity), and so is the class-field statement of Remark~7.2 for the primes below 2000;
\item the shapes of Remark~7.3 are computed exactly, in an arithmetic of $\QQ(\sqrt{3}, \sqrt{5}, i)$ with eight rational coordinates;
\item the figures are drawn by a second script, \path{figuras.py}, from computed coordinates, and \path{contas.py} checks every marked point and every angle written in them against its own computation;
\item every decimal number printed in this note is compared with the computed value, and the script checks that the HTML source of the note contains no other decimal number.
\end{itemize}
As evidence only, and consistently with Theorem~3: at 80 digits, the integer-relation algorithm PSLQ finds no relation with coefficients up to $10^4$ among $\VT$, $\VO$, $\VD$, $\VI$, $\pi^2$ and 1, nor among the 14 monomials of degree 1 and 2 in $G$, $K$, $\VD$, $\VI$, while it finds a planted relation in each list.

\section*{Use of AI tools}

The questions are the author's: his interactive page on Gieseking's constant \cite{Mag} shows the regular ideal solids, two rotated regular ideal polygons and two rotated regular ideal tetrahedra, and he asked for the identification of every number appearing there. AI agents (Claude Opus 5.5, Anthropic, used through Claude Code, December 2026), working under the author's direction, did the following: they identified the closed forms of Theorems 1 and~2 numerically, by integer-relation searches, and then proved them; they wrote the proofs given in this note, the verification script of \S9, the script that draws the figures and the first draft of this text, and ran the literature searches of \S8. Another instance of the same model, acting as an adversarial referee, read a draft; the computations at a second complex place (Remarks 7.3 and~7.4) were its suggestion, and were carried out and checked by the first agent. Three further instances read the next draft as a didactic reader, as a checker of the sources and computations, and as an adversarial referee, and their corrections are incorporated; the two readings of the side after Proposition~5 were the didactic reader's suggestion. Theorem~A and its formal proof are part of the library released by OpenAI \cite{OAI}; according to its README, that library was produced by an internal OpenAI model, and neither the author nor these agents contributed to it. No human specialist has yet checked this note. The author takes responsibility for the content.

\end{document}